\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[authoryear,round]{natbib}
\setcitestyle{aysep={}}
\usepackage{pdfpages}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Astar}{A^{*}}
\title{Condorcet Winning Sets of Size Three for Elections with up to Eleven Candidates}
\author{Victoria Portnaia-Sharp\\
Faculty of Mathematics, Kyiv School of Economics, Kyiv, Ukraine\\
Correspondence: \texttt{vportnaia@kse.org.ua}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A Condorcet winning set is a committee such that, for every alternative outside it, strictly fewer than half of the voters prefer that alternative to every committee member. We prove that every election with at most eleven alternatives has a Condorcet winning set of size at most three. The result allows arbitrary probability weights on strict rankings and treats opposition by exactly half of the electorate as a defeat. The proof reduces a hypothetical counterexample to finite Boolean formulas using a small number of representative rankings and consequences of pairwise ties. In the eleven-alternative case, a bound on challenges to pairs gives an exhaustive division into twenty-four formulas. Each is refuted by a certificate checked using reverse unit propagation. The formulas do not depend on the number of voters. As a further result, we rule out twelve-alternative counterexamples when at least ten alternatives can lead rankings consistent with the implications imposed by tied comparisons. This includes all profiles in which ten or more alternatives receive positive first-place weight.
\end{abstract}


\section{Introduction}

Elkind, Lang, and Saffidine introduced Condorcet winning sets as a set-valued extension of the Condorcet winner \citep{elkind}. The size of the smallest winning set is the \emph{Condorcet dimension}. Some elections require three members \citep{elkind}. The general upper bound is five \citep{song}. A recent preprint contributed by Ramakrishnan and Wang provides an explicit construction requiring at least four \citep{hexagon}. This raises the finite extremal question of how many alternatives are needed for a dimension-four election.

Zilberstein, Martins, and Berker obtain bounds below the majority threshold for elections with up to eight alternatives by mixed-integer programming \citep[Table~2]{milp}. Seelman's publicly available certificate project gives exact bounds for seven and eight alternatives \citep{irse}. We address the next three sizes together and give a restriction at size twelve.

\begin{theorem}\label{thm:main}
Every probability distribution on the strict rankings of a nonempty set of at most eleven alternatives admits a Condorcet winning set of size at most three.
\end{theorem}

\begin{theorem}\label{thm:twelve}
Consider a probability distribution on the strict rankings of twelve alternatives. If at least ten alternatives can be first in rankings compatible with its tied-challenge implications, as defined in Section~\ref{sec:twelve}, there is a Condorcet winning set of size at most three.
\end{theorem}

Theorem~\ref{thm:main} gives twelve as a lower bound on the number of alternatives in any election of dimension at least four. The proof works with comparison and challenge signs rather than ballot weights. It uses a necessary Boolean formula for each case: a counterexample supplies a satisfying assignment to the formula. This one-way reduction suffices for the certificate argument.

\section{Preliminaries and structural bounds}

Write \(C\) for the alternative set, \(m=|C|\), and \(x>S\) for the event that \(x\) precedes all of \(S\). For \(x\notin S\), call \(x\) a \emph{challenger} to \(S\) when \(\Prob(x>S)\ge 1/2\). A winning set has no challenger. Enlarging a winning set preserves winning. Also, padding by alternatives unanimously placed below all originals preserves the existence of a winning set of size at most a given size. To see the latter implication from the padded election to the original one, intersect a winning set with the original alternatives. This intersection is nonempty because an all-padding set is challenged by every original alternative.

Write \(A\) for the alternatives leading positive-weight ballots, \(t=|A|\), and \(p_a\) for the first-place weight of \(a\). For a set \(S\), let \(p(S)=\sum_{a\in S\cap A}p_a\). If \(p(S)>1/2\), then \(S\) wins. In a counterexample to a winning set of size three, \(t\ge 6\), \(p(S)\le 1/2\) for every triple, and every one or two first-place weights sum to strictly less than \(1/2\). For the last statement, a third positive first-place weight could otherwise be added. When \(t=6\), a triple of \(A\) and its complement each have weight exactly \(1/2\). Consequently all six first-place weights equal \(1/6\).

The following two observations are used in both encodings. If \(x\) challenges \(S\) and ties \(y\in S\) pairwise, then \(x>S\) and \(x>\{y\}\) agree on the support. If two challenge events are disjoint and each has weight at least \(1/2\), their union contains the support.

\begin{lemma}\label{lem:five}
Every election on at most five alternatives admits a winning set of size at most two.
\end{lemma}

\begin{proof}
By padding, use five alternatives. Choose a challenger for each of the ten pairs in a hypothetical counterexample. This gives \(3^{10}=59\,049\) choices. For each choice start with the set \(U\) of all \(120\) rankings. For selected events \(E,F\) with \(U\cap E\cap F=\varnothing\), replace \(U\) by \(U\cap(E\cup F)\). The two events are disjoint on the putative support, so the replacement preserves the inclusion of the support in \(U\). Exact enumeration by \texttt{check\_five.py} finds \(U=\varnothing\) for all choices after at most two sweeps over event pairs. The implementation uses integer bit masks for the sets of rankings.
\end{proof}

Write \(D_{xy}\) for the strict pairwise win \(\Prob(x>\{y\})>1/2\), and let \(W_f\) be the opponents that \(f\) does not strictly beat. If \(|W_f|\le 5\), Lemma~\ref{lem:five} gives a winning set \(P\) of size at most two in the restriction to \(W_f\). For \(W_f=\varnothing\) take \(P=\varnothing\). Then \(\{f\}\cup P\) wins: an outsider in \(W_f\) cannot challenge \(P\), and an outsider outside \(W_f\) cannot challenge \(f\). Thus every alternative in a counterexample has at most \(m-7\) strict pairwise wins.

For \(f\in A\), fix a positive-weight representative ranking \(r_f\) with \(f\) first. Orient pairwise comparisons on \(W_f\) in the strict majority direction when there is one, and reverse their order in \(r_f\) when tied. A challenger to \(\{f,y,z\}\), for \(y,z\in W_f\), is a common in-neighbor of \(y,z\) in this tournament. In a tied comparison with a target, this follows from equality of the half-events, because the challenge fails on \(r_f\). A vertex and any one of its in-neighbors must themselves have a common in-neighbor. Consequently every in-neighborhood is nonempty and induces a tournament with positive indegree at each vertex. It has at least three vertices. The average indegree gives \(|W_f|\ge 7\) and hence a cap of \(m-8\) strict wins for each \(f\in A\).

\section{The representative-ranking encoding}\label{sec:representatives}

The formulas in this section cover \(m=10\), \(t=6,\ldots,10\), and \(m=11,t=6\). For \(m=11\) there is one additional consequence of the already checked \(m=10\) result. Each alternative \(x\) is the sole challenger to some triple. Delete \(x\), choose a winning set on the ten remaining alternatives, and enlarge it to a triple. Restoring \(x\) makes that triple lose, with \(x\) its only possible challenger.

Label the first-place alternatives \(0,\ldots,t-1\). On \(r_0\), sort the remaining first-place labels and the labels outside \(A\) within their respective groups. The groups may interleave. The formula has strict pairwise signs \(D_{xy}\), comparisons \(R_f(x,y)\) on each representative, and marks \(H_{x,S}\) for selected challengers to triples. The clauses are as follows.

\begin{enumerate}
\item Opposite strict signs cannot both hold. Outdegrees satisfy the caps \(m-7\) and \(m-8\). Each \(R_f\) is an ordering with \(f\) first. The comparison variables use opposite literals for opposite directions, with both cyclic orientations of every three alternatives forbidden.
\item Each triple has at least one mark. If \(H_{x,S}\) holds, \(D_{yx}\) is false for every \(y\in S\). When \(D_{xy}\) is also false, a comparison \(R_f(x,y)\) forces \(x\) above the whole triple on \(r_f\). This follows from equality of the tied half-events.
\item When \(t=6\) and \(S\subseteq A\), a challenger to \(S\) must precede all of \(S\) on every representative with first alternative outside \(S\). The rankings with first alternative outside \(S\) have total weight \(1/2\) and contain the challenge event.
\item If \(x\in T\) and \(y\in S\), the challenge events \(x>S\) and \(y>T\) are disjoint. If both marks are set, their union contains each \(r_f\). In particular the two marks are incompatible when a first-place alternative belongs to both committees.
\item For \(m=11\), a clause for each \(x\) requires a mark with head \(x\). The sole-challenger property justifies the clause.
\end{enumerate}

The auxiliary literals for preceding a triple on a representative encode the conjunction of the three comparisons, or the constant false if that representative's first alternative is in the triple. Actual pairwise signs, the chosen representatives, and marks on all actual challenges satisfy all the clauses. The five formulas on ten alternatives are refuted by checked certificates. Padding completes the ten-alternative bound and justifies the extra clause for eleven.

\section{The pair-challenge encoding}\label{sec:pairs}

For distinct \(u,v\), set \(B_{uv}=\{x\notin\{u,v\}:\Prob(x>\{u,v\})\ge 1/2\}\). In a counterexample \(B_{uv}\) is nonempty by extending the pair to a triple. Every member \(z\) of \(B_{uv}\) has another member \(x\) that challenges \(\{u,v,z\}\). These challenges give a directed graph of positive indegree on \(B_{uv}\). If the pair meets \(A\), opposite arcs would give disjoint half-events that both fail on some positive-weight ballot. Thus \(|B_{uv}|\ge3\) in that case, with a directed three-cycle in the equality case. For a pair disjoint from \(A\) the general lower bound is two.

If \(x\) ties \(y\in A\), the half-event \(x>\{y\}\) excludes first place for \(y\) and for every \(z\in A\) with \(x\in B_{yz}\). At least three first-place classes remain. An outside alternative \(x\notin A\) therefore supplies at most
\[
E(t)=\left\lfloor\frac{4(t-1)+(t-4)^2}{2}\right\rfloor
\]
incidences over pairs in \(A\) for \(m=11\), using the cap of four strict wins. Indeed, the graph of pairs challenged by \(x\) has degree at most \(t-1\) on each strict-win target and at most \(t-4\) elsewhere. Two distinct heads for a triple inside \(A\) would yield disjoint challenges both failing when the common target is first. Hence internal contributions are at most \(\binom t3\). Dividing the bound \(\binom t3+(11-t)E(t)\) by \(\binom t2\) bounds the minimum pair count \(k\).

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
\(t\) & Upper bound on incidences & Possible \(k\) & Formulas & Encoding\\
\midrule
6 & --- & --- & 1 & Representatives\\
7 & 99 & 3 or 4 & 9 & Pairs\\
8 & 122 & 3 or 4 & 8 & Pairs\\
9 & 140 & 3 & 3 & Pairs\\
10 & 156 & 3 & 2 & Pairs\\
11 & 165 & 3 & 1 & Pairs\\
\bottomrule
\end{tabular}
\caption{Case coverage for eleven alternatives.}
\end{table}

Select a minimizing pair from \(A\) and label it \(\{0,1\}\). Split by how many of its \(k\) challengers are inside and outside \(A\). If \(k=3\), the three-cycle can be put in either labeled orientation by swapping two of its members from the same group. The unused labels are sorted within each group by \(r_0\). If \(k=4\), the challenger labels within each group are also sorted by \(r_0\).

Besides comparison and strict-majority variables, the pair formula uses actual pair-challenge signs \(P_x(u,v)\) and actual triple-challenge marks \(H_{x,S}\). The following are exactly the properties used in the generator, up to their direct translations into clauses.

\begin{enumerate}
\item A pair challenger does not strictly lose to either target. On each representative, a tied target's comparison implies the other comparison needed for the challenge. All pairs obey the lower bounds of two and three, and pairs inside \(A\) have at least \(k\) challengers. The distinguished pair has the prescribed exact set.
\item The graph bound for tied targets at first-place alternatives is imposed directly. Inside a triple, all three pair-challenge heads are forbidden jointly. Two heads are forbidden if their common target can be first.
\item If \(x\) ties \(y,z\) and challenges \(\{y,z\}\), the half-events \(x>\{y\}\) and \(x>\{z\}\) agree on the support. For every fourth alternative \(w\), the two pair marks \(P_x(y,w),P_x(z,w)\) then have equal truth values.
\item Every triple has a challenger and each challenger also challenges all three component pairs. Every alternative challenges some triple by the deletion argument. For a distinguished pair with three challengers the selected three-cycle enforces the corresponding triple marks.
\end{enumerate}

There is one dependency between cases. For \(t=7,k=4\), the splits \((0,4),(1,3),(3,1),(4,0)\) are first excluded. A counterexample with minimum four therefore has no pair inside \(A\) with exactly four challengers of one of these compositions. These consequences are used in the final \((2,2)\) formula. The twenty-four independently checked refutations exhaust Table~1. This proves Theorem~\ref{thm:main}.

\section{Twelve alternatives}\label{sec:twelve}

A ranking is \emph{compatible} if, whenever \(x\) ties \(y\) pairwise and \(P_x(y,z)\) holds, it satisfies \(x>y\Rightarrow x>z\). Here the comparisons in the implication refer to the ranking being tested. Let \(\Astar\) consist of the alternatives that lead some compatible ranking. Then \(A\subseteq\Astar\). Choose \(r_f\) for each \(f\in\Astar\) from the compatible rankings. These rankings need not have positive ballot weight. In the pair encoding, the no-opposite-arcs argument still holds when the anchor pair meets \(\Astar\). The opposite challenges would force a pairwise tie between their heads and make the two corresponding implications inconsistent with a compatible representative led by the anchor. The tied-target degree bound also extends to \(\Astar\), because the actual first-place classes all lie in it.

The case reduction is recorded in the supplementary proof notes (Online Resource 1) and summarized here. Theorem~\ref{thm:main} yields a private triple challenge for every alternative, by deletion. The degree bounds are five overall and four for a possible first. For the second bound, work on \(W_f\) with the arc \(x\to y\) when \(P_x(f,y)\) holds. Opposite arcs are impossible on \(r_f\), and every pair has a common in-neighbor by the existence of a triple challenger. The indegree argument from Section~2 gives \(|W_f|\ge7\).

The all-twelve and eleven-member cases for \(\Astar\) have minimum pair count three by the incidence bound. They are excluded by the pair formulas and the further consequence that an alternative outside \(\Astar\) cannot be moved to the front of any compatible ranking. Such a move must violate some tied-challenge implication with that alternative as consequent target. This gives additional clauses for the outside alternative.

For \(|\Astar|=10\), write \(k=\min_{\{u,v\}\subset\Astar}|B_{uv}|\). Internal incidences are at most \(\binom{10}{3}=120\), and each of the two outsiders supplies at most 37 by counting degrees in its pair graph. Thus \(k=3\) or \(4\). If \(k=4\), at least 60 outside incidences occur. At least 15 pairs have both outsiders as challengers. If all those pairs exceeded four, the total would be at least \(4\binom{10}{2}+15=195\), exceeding the bound \(194\). A minimum pair with composition \((2,2)\) therefore exists. Its formula is refuted. Its extra constraints count outside incidences and use the equality of half-events at tied targets.

For \(k=3\), the four-win case at a possible first \(f\) gives \(|W_f|=7\). The arc graph on \(W_f\) has indegree exactly three at every vertex, so a pair \(\{f,y\}\) of possible firsts realizes the minimum. Three formulas exclude the three possible compositions of its challenger set. Three further formulas exclude the case when all possible firsts have at most two strict wins. Hence some possible first has exactly three. For each such \(f\), the arc graph on its eight opponents has at most 28 arcs and at least three incoming arcs per vertex. There are at least four vertices of indegree three, at least two of them possible firsts. The two refutations for anchors with outside challengers imply that some such anchor \(y\) has all three challengers in \(\Astar\). Specifically the composition \((1,2)\) is directly excluded, and the \((2,1)\) formula excludes the situation where all eligible indegree-three anchors have that composition.

Finally fix a three-win \(f\), label it 0, and label its earliest possible-first anchor of composition \((3,0)\) on \(r_f\) as 1. Rotate the cycle of the three challengers so its first label is earliest among them on \(r_f\). Every other possible first with exactly three strict wins also has such an anchor. One may therefore impose these existence constraints, together with the labeling rule for \(0,1\). Split according to how many of the two alternatives outside \(\Astar\) are strictly beaten by 0. The three formulas are refuted. The same remaining case also has a single refutation using a formula without this last split or the additional anchor-existence clauses. This proves Theorem~\ref{thm:twelve}. In particular every twelve-alternative counterexample has \(6\le|\Astar|\le9\).

\section{Verification and scope}

The supplementary files supply the formula generators, case manifests, exact five-alternative enumeration, a separate certificate checker, and instructions for regenerating and checking the traces. The manifests include hashes of the regenerated formulas. CaDiCaL 2.1.2 produced the traces. A reverse unit propagation step checks a proposed clause by assuming all its literals false and propagating the cited active clauses to a contradiction. The checker processes these additions until an empty clause is derived. Deletion of active clauses only weakens the premises. The checker uses discrete logical operations throughout.

The certificates establish unsatisfiability of the generated formulas. The arguments above and the supplementary notes supply the implication from a hypothetical election to a satisfying assignment. The checker and that implication have not been formalized in a proof assistant.

\section*{Statements and Declarations}

\noindent\textbf{Funding.} The author received no funding for this work.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Code and data availability.} The article uses no empirical data. The generators, certificate checker, formula fingerprints, and instructions for reproducing the proofs are available in Online Resource 1.

\medskip
\noindent\textbf{Use of generative AI.} OpenAI Codex assisted in developing and checking the mathematical reductions, implementing the formula generators and verification workflow, and drafting this manuscript. CaDiCaL generated the logical certificates, which were checked separately from the solver.

\medskip
\noindent\textbf{Online Resource 1.} Formula generators, verification software, proof notes, and certificates for the two theorems.

\clearpage
\section*{Online Resource 1}
The supplied proof supplement follows. The ancillary files contain Python
generators, case data, and LRAT certificates as uncompressed text.
For each certificate, concatenate its numbered \texttt{.log} parts in
the order given in the ancillary proof index. The index gives a
SHA-256 digest of the concatenated bytes. Gzip the resulting LRAT
file where the original verification instructions expect \texttt{.lrat.gz}.
\includepdf[pages=-,pagecommand={}]{proof-supplement.pdf}
\end{document}